\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=27mm,right=27mm,top=24mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Bernardo Quintero},
 pdftitle={Exact and linear corrections to generalized Turán numbers for bicliques}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\N}{\mathcal N}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\code}[1]{\texttt{\small #1}}
\title{\bfseries Exact and linear corrections to generalized Turán numbers for bicliques}
\author{Bernardo Quintero\\[-1pt]\small\href{https://orcid.org/0009-0001-4667-150X}{ORCID 0009-0001-4667-150X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine when a complete bipartite graph with parts of size $b$ and $n-b$
maximizes the number of copies of $K_{b,a}$ in a $K_{b+1,t}$-free graph.
For $1\le b<t<a$ the criterion holds from $n=2ab$ onwards.
It corrects one alternative in a theorem of Gerbner and Patkós and yields
infinitely many exceptions to the published criterion. The first one satisfies
$\ex(n,K_{3,7},K_{4,6})=\binom{n-3}{7}$ for every $n$.
For $t=b+1$ and $b\ge2$ we determine the entire linear correction, including its periodic
remainder, for $n\ge4b^2$. A single graph attains the maximum simultaneously
for every $b+2\le a\le 2b$. For $t>2b$ we determine
the linear coefficient and reduce the periodic remainder to an optimization
on fewer than $3b$ vertices. The criterion, the first exception and the
square case are formalized in Lean.
\end{abstract}

\section{The correction to the complete bipartite construction}

For simple graphs $J$ and $F$, let $\ex(n,J,F)$ denote the maximum number
of unlabelled, not necessarily induced copies of $J$ in an $n$-vertex graph
containing no copy of $F$, as in Alon and Shikhelman~\cite{AS}. We consider
\[
 E(n,b,a,t)=\ex(n,K_{b,a},K_{b+1,t}),\qquad 1\le b<t<a.
\]
The two parts of a counted copy are distinguished by size. A pair of vertex
sets of the indicated sizes with all cross edges present specifies one copy,
irrespective of edges inside either set. We take $\binom{x}{j}=0$ for $x<j$,
including negative $x$ when discussing small orders.

For a survey of these counting problems see Gerbner and Palmer~\cite{GPa}.
Here the smaller part of the counted biclique is one vertex short of the
smaller forbidden part. Janzer, Longbrake and Yepremyan~\cite{JLY} treat a
different range in which both counted parts are larger than the smaller
forbidden part, of size two or three, and the other forbidden part is
sufficiently large.

The graph $K_{b,n-b}$ is admissible for $n\ge b$ and contains
$L=\binom{n-b}{a}$ copies. Gerbner and Patkós~\cite[Theorem~1.5(iii)]{GP}
state that for fixed parameters every sufficiently large extremal graph
contains this graph, with a stability estimate. Their part~(iv) distinguishes
between equality with $L$ and an additional term of order $n$.
Our first result gives a revised criterion and a uniform range of orders.
The proof is independent of that stability theorem.

\begin{theorem}\label{th:criterion}
Let $1\le b<t<a$, $d=t-1$, $r=d-b$, and define
\begin{equation}\label{eq:B}
 B=\min\{b+d,\ \max\{2b,\ d+\lfloor b/2\rfloor,\ 3r\}\}.
\end{equation}
For $n\ge2ab$ put $L=\binom{n-b}{a}$. Then $E(n,b,a,t)=L$ if and only if $a>B$. In fact
\begin{equation}\label{eq:excess}
 \floor{\frac{n-b}{B}}\binom Ba
 \ \le\ E(n,b,a,t)-L\
 \le (n-b)\binom{b+d}{b}\binom{b+d}{a}.
\end{equation}
Every admissible graph with at least $L$ copies contains $K_{b,n-b}$.
\end{theorem}

Thus the gain for fixed parameters is linear exactly when $a\le B$.
To compare with~\cite[Theorem~1.5(iv)]{GP}, interchange their names for
the two part sizes of the counted graph. For $b\ge2$ the published condition
for a linear gain becomes
\begin{equation}\label{eq:gp}
 a<b+t\quad\text{and}\quad
 (a\le 2b\ \text{or}\ 2b<t\ \text{or}\ a+b<2t-1).
\end{equation}
Only the third alternative can be too permissive. The following corollary
specifies the full range of disagreement.

\begin{corollary}\label{th:gap}
Let $2\le b<t<a$, $d=t-1$ and $r=d-b$.
The parameters where \eqref{eq:gp} predicts a linear gain and the actual
gain is zero for all $n\ge 2ab$ are precisely
\[
 b<2r,\qquad r<b,\qquad
 \max\{d+\lfloor b/2\rfloor,3r\}<a\le b+2r .
\]
Every integer $b/2<r<b$ gives such an example with $t=b+r+1$ and $a=b+2r$.
\end{corollary}
\begin{proof}
If $r\ge b$, both tests allow every $a\le b+d$. If $2r\le b$,
both cut off at $2b$. Between these cases the published cutoff is $b+2r$.
The difference between it and \eqref{eq:B} is
$\min\{r-\lfloor b/2\rfloor,b-r\}$, which is positive.
\end{proof}

The distinction concerns both parities. In the last construction on
page~8 of~\cite{GP}, the two proposed core parts have sizes
$b-\lfloor(t-1)/2\rfloor$ and $\lceil(t-1)/2\rceil$. For even $t$
these add to $b+1$. For the odd example $(b,t,a)=(5,9,11)$, the proposed
exterior $K_{4,7}$ also creates a forbidden graph. Six vertices on the
side of size seven have nine common neighbours, four in that block and
five in the core. A forbidden copy can meet the core in an independent
set of the copy. The proof below counts common neighbours in every placement.

The first exception, in increasing order of $b$, admits a result with
no restriction on the order.
\begin{theorem}\label{th:all}
For every nonnegative integer $n$,
\[
 \ex(n,K_{3,7},K_{4,6})=\binom{n-3}{7}.
\]
For $n\ge10$ a $K_{4,6}$-free graph is extremal if and only if it contains
$K_{3,n-3}$.
\end{theorem}

When $t=b+1$, Theorem~\ref{th:criterion} leaves a linear correction to be
evaluated for $b+2\le a\le2b$. We give the exact answer in this range.
Write $c=b$, $m=n-c$ and $f(h)=\binom{c+h}{a}$. For integers $N\ge0$ and $0\le D\le c$
define $M(N,D)$ with $c,a$ fixed by the recurrence
\begin{equation}\label{eq:M}
 M(N,D)=
 \begin{cases}
 f(N)& D=0,\\
 0&0<D,\ N\le D,\\
 f(N-D)+M(D,2D-N)&D<N<2D,\\
 2\lfloor N/(2D)\rfloor f(D)+M(N\bmod 2D,D)&0<2D\le N .
 \end{cases}
\end{equation}
Each recursive call has fewer vertices.

\begin{theorem}\label{th:square}
If $c\ge2$, $c+2\le a\le2c$ and $n\ge4c^2$, set $m=n-c$. Then
\[
 \ex(n,K_{c,a},K_{c+1,c+1})=\binom ma+M(m,c).
\]
Every extremal graph has an independent $c$-set joined to all $m$ remaining
vertices. The graph induced on those $m$ vertices has maximum degree at most
$c$ and contains $\lfloor m/(2c)\rfloor$ components isomorphic to $K_{c,c}$.
A single graph realizes the maximum for all the indicated $a$ simultaneously.
\end{theorem}

For $m=2cp+v$ with $0\le v<2c$, the correction is
$2p\binom{2c}{a}+M(v,c)$. Hence it is $(m/c)\binom{2c}{a}$ plus a
bounded periodic function of $m$ for fixed $c,a$. The two largest values of
$a$ give particularly simple corrections,
\[
 M(m,c)=
 \begin{cases}
  2p & a=2c,\\
  4cp+\mathbf{1}_{v=2c-1} & a=2c-1,\ c\ge3.
 \end{cases}
\]
In the interior even a small residue can require a different graph.
For $c=4$, $a=6$, $v=6$, a residual $K_{2,2,2}$ supplies three copies
in the correction, whereas a residual $K_{2,4}$ supplies one.

When the forbidden part grows past $2b$, a different pattern emerges.
A vertex can now be adjacent to two or more full classes of twins. This
changes the slope and introduces a parity constraint. Even so, the
size of the remaining optimization depends only on $b$.

\begin{theorem}\label{th:long}
Let $b\ge2$, $2b+1\le t<a\le b+t-1$ and $n\ge2ab$.
Write $d=t-1$, $k=\lfloor d/b\rfloor$ and $m=n-b$. Then
\[
 E(n,b,a,t)=\binom ma+\frac{km}{d}\binom{b+d}a+\psi(m),
\]
where $\psi$ has period $2d/\gcd(k,d)$. The exact rule in
Section~\ref{sec:long} uses at most one optimization over graphs
on at most $3b-2$ vertices. No optimization is needed if $k$ is
even, if the remainder of $d$ modulo $b$ is below $a-d$,
or if $a>d+b/2$.
\end{theorem}

For example, for $(b,t,a)=(2,6,7)$ the correction is
$\lfloor 2m/5\rfloor$, while for $(2,7,8)$ it is
$2\lfloor m/4\rfloor$. The proof must also account for sets that
overlap. For $(b,t,a)=(4,15,16)$ at $n=140$ the last three copies
in the correction come from three different four-sets on six vertices.

Section~\ref{sec:cut} forces the complete cut.
Section~\ref{sec:threshold} finds the largest common neighbourhood
away from its core. Section~\ref{sec:square} treats the square
forbidden graph and Section~\ref{sec:example} settles the first
exception at every order. Section~\ref{sec:long} determines the
correction for $t>2b$. Section~\ref{sec:formal} describes the
formal proofs of the first four results.

\section{A finite threshold for a complete cut}\label{sec:cut}

Write $N(T)$ for the common open neighbourhood of a set $T$ and $d_T=|N(T)|$.
In particular $N(\varnothing)$ is the whole vertex set. For any admissible
graph $G$ the number of copies equals
\begin{equation}\label{eq:count}
 \N(G)=\sum_{|T|=b}\binom{d_T}{a}.
\end{equation}
The common neighbourhoods of distinct $b$-sets intersect in at most
$d=t-1$ vertices, since the union of the two sets contains at least
$b+1$ vertices. Since $a-1\ge d+1$, the families of
$(a-1)$-sets contained in their neighbourhoods are disjoint. In particular
an $a$-set contributes at most once.

\begin{lemma}\label{lem:cut}
Let $n\ge a+b$ and suppose
\begin{equation}\label{eq:half}
 (n-a)\binom n{a-1}<2a\binom{n-b}{a}.
\end{equation}
If $\N(G)\ge L$, some $b$-set is adjacent to its entire complement.
Condition \eqref{eq:half} holds for $n\ge 2ab$.
\end{lemma}
\begin{proof}
Let $m$ be the largest $d_T$, so $m\ge a$, and suppose $m\le n-b-1$.
Fix one largest neighbourhood. Every other one has size at most
$\min(m,n-m+d)$. Put
\[
 u=\max\{0,\min(m,n-m+d)-a+1\},\qquad v=m-a+1-u.
\]
Then $u,v\ge0$, $u+v>0$ and $2u+v\le n-a$. The last inequality uses
$m\le n-1$ if $u=0$ and $d\le a-2$ otherwise.
Using $a\binom{x}{a}=(x-a+1)\binom{x}{a-1}$, reserve
$\binom m{a-1}$ sets for the largest neighbourhood and count the remaining
$(a-1)$-sets at most once. This gives
\[
 a\N(G)\le u\binom n{a-1}+v\binom m{a-1}.
\]
The first binomial coefficient is strictly less than $2aL/(n-a)$.
For the second we have
\[
 (n-a)\binom m{a-1}<(n-b)\binom{n-b-1}{a-1}=aL .
\]
Hence $a\N(G)<(2u+v)aL/(n-a)\le aL$, a contradiction.
Finally, a uniform $a$-subset meets any given $b$-set with probability
at most $ab/n$. For $n\ge2ab$ it follows that $L\ge\frac12\binom na$,
which implies \eqref{eq:half} since $n-a<n-a+1$.
\end{proof}

We call such a $b$-set $C$ a \emph{core} and put $X=V(G)\setminus C$.
Write $F=G[C]$ and $H=G[X]$, so $G$ is the join of $F$ and $H$.
Any $x\in X$ together with $C$ has at most $d$ common neighbours,
giving $\Delta(H)\le d$.

\section{The largest other neighbourhood}\label{sec:threshold}

\begin{lemma}\label{lem:mixed}
In an admissible join as above every $b$-set different from $C$ has at
most $B$ common neighbours. For each complete block of $B$ exterior
vertices we can realize one such $b$-set with $B$ common neighbours,
using a common choice of $F$ for all blocks.
\end{lemma}
\begin{proof}
Write $p=b-j$ for the number of vertices of the set in $C$, so that $j\ge1$
lie in $X$. Let $q$ and $y$ be the numbers of common neighbours in $C$
and $X$ respectively. We have $q\le j$ and $y\le d$, which gives the
bound $q+y\le b+d$. Suppose $q+y>2b$. Then $y>b$, and $b+1$ of the
exterior neighbours see all of $C$ and all $j$ exterior vertices of the
set. Thus $b+j\le d$ and $j\le r$.

If $q\le p$, then $q\le\min(j,b-j)\le\lfloor b/2\rfloor$. Otherwise
take $p+1$ common neighbours in $C$ and the $j$ original exterior vertices.
These $b+1$ vertices have at least $p+y$ common neighbours. Consequently
\[
 q+y\le d+j-p=d+2j-b\le 3r.
\]
This proves the upper bound in both cases.

For attainment put $k=\lfloor b/2\rfloor$. Select a row of the table
with first entry $B$ for which the indicated condition holds. Here
$\overline K_b$ is an independent set. Use disjoint copies of the indicated
block in $H$ and leave unused vertices isolated in $H$.
\begin{center}
\begin{tabular}{@{}clcc@{}}
\toprule
Size & Available when & $F$ & Block in $H$\\
\midrule
$2b$ & always & $\overline K_b$ & $K_{b,b}$\\
$b+d$ & $r\ge b$ & $\overline K_b$ & $K_{b,d}$\\
$d+k$ & $r<b$, $d+k>2b$ & $K_{b-k,k}$ & $K_{k,d}$\\
$3r$ & $r<b$, $3r>2b$ & $K_{b-r,r}$ & $K_{r,2r}$\\
\bottomrule
\end{tabular}
\end{center}
In the first two rows take the first side of the exterior block. In the
last two rows take the first side of each of the core and exterior
bicliques. These sets have size $b$ and the claimed number of neighbours.

To check admissibility consider $b+1$ vertices, with $i\ge1$ in $X$.
Their number of common neighbours is the sum of the two internal
common-neighbour counts. With an independent core, $i\le b$ gives
at most $d$ immediately. For $i=b+1$ the exterior count is zero in
the first row and at most $b\le r$ in the second. The core count is $b$.
In the third row $r>b-k\ge k$. For $i\le k$ the core count vanishes
and the exterior count is at most $d$. For $i>k$ these counts are at
most $b$ and $k$. In the last row $r>b-r$. For $i\le r$ the bounds are
$b-r$ and $2r$, and for $i>r$ they are $b$ and $r$. Every sum is at
most $d$. These bounds also hold when the exterior vertices lie in
different blocks, in which case their internal common neighbourhood is empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:criterion}]
The baseline forces a core by Lemma~\ref{lem:cut}. Its own contribution
in \eqref{eq:count} is $L$. Each other contributing $b$-set has an
exterior common neighbour since $a>b$. There are $n-b$ choices for
this neighbour, whose degree is at most $b+d$. Thus there are at most
$(n-b)\binom{b+d}{b}$ such sets. Each meets the exterior, so its common
neighbourhood is contained in the neighbourhood of one of its exterior
vertices and has size at most $b+d$. This proves the upper bound
in \eqref{eq:excess}. Lemma~\ref{lem:mixed} gives the lower bound and excludes
any gain for $a>B$. If $a\le B$, then $n-b\ge b+d\ge B$ by $n\ge2ab$,
so the lower bound is positive.
\end{proof}

For the specific case $b=3$, $t=6$, the upper bound $B=6$ has a short
interpretation. Seven neighbours would force $q\ge2$, $y\ge4$ and
$2\le j\le r=2$. Thus $p=1$, $q=2$, $y=5$. The two core neighbours and
the two exterior vertices would see the original core vertex and all five
exterior neighbours, giving a $K_{4,6}$. Hence any admissible graph with
a core already has exactly $\binom{n-3}7$ copies, at every order.

\section{The exact correction for a square forbidden graph}\label{sec:square}

Assume $n\ge4c^2$, $c+2\le a\le2c$ and $t=c+1$. Since $n\ge2ac$,
every maximizer has a core $C$ of size $c$. Retain $F,H,X$ from
Section~\ref{sec:cut}, with $m=|X|$ and $\Delta(H)\le c$.
We first exclude edges in $F$, keeping a quantitative loss at each level.

\subsection{The loss from an edge in the core}

An $a$-set contributes precisely when it has $c$ common neighbours.
The $a$-sets in $X$ give the baseline. Write each other one as
$T\cup Q$ with $T\subseteq C$, $Q\subseteq X$, $\ell=|T|\ge1$ and
$q=|Q|=a-\ell\ge a-c\ge2$. Write $d_F(T)$ and $d_H(Q)$ for the internal
common-neighbour counts. A pair contributes precisely when
\begin{equation}\label{eq:level}
 d_F(T)+d_H(Q)=c .
\end{equation}
Here $d_F(T)\le c-\ell$, so a contributing pair has $d_H(Q)>0$
and hence $q\le c$. In particular $2\le a-c\le\ell,q\le c$.

\begin{lemma}\label{lem:loss}
If $F$ has an edge, the number of pairs at level $\ell$ satisfying
\eqref{eq:level} is at most
\begin{equation}\label{eq:penalty}
 \frac mc\binom c\ell\binom cq
 \left(1-\frac{\ell-1}{c(c-1)}\right).
\end{equation}
\end{lemma}
\begin{proof}
Assume the level is nonempty. Let $u$ be the maximum of $d_F(T)$ on
$\ell$-sets and $v$ the maximum of $d_H(Q)$ on $q$-sets. We can combine
the two maximizing sets. Their union has at most $c$ common neighbours,
so $u+v=c$ and both maxima must be attained in every contributing pair.

Suppose $u>0$. Fix a maximizing $Q$ and delete any one vertex from a
maximizing $T$. The remaining $\ell-1$ vertices have exactly $u$ internal
common neighbours. Indeed, their union with $Q$ still has size at least
$c+1$, so it has at most $c$ common neighbours. Reinserting a vertex
must preserve all $u$ neighbours, and none of those $u$ vertices has
a loop. Counting all deletions bounds the number of maximizing $T$ by
\[
 \frac{1}{\ell}\binom c{\ell-1}(c-\ell+1-u)
 =\binom c\ell\frac{c-\ell+1-u}{c-\ell+1}.
\]
The number of maximizing $Q$ is at most $m\binom cq/(c-u)$ by counting
pairs of an exterior vertex and a $q$-subset of its neighbourhood in $H$.
The product gives a factor
\[
 1-\frac{u(\ell-1)}{(c-\ell+1)(c-u)}
 \ \le\ 1-\frac{\ell-1}{c(c-1)}
\]
relative to $(m/c)\binom c\ell\binom cq$.

If $u=0$, then $v=c$. Each maximizing $Q$ consists of vertices of
degree $c$ in $H$ with identical open neighbourhoods. Every such class
has size at most $c-1$. Otherwise $c$ vertices of the class and one
nonisolated vertex of $F$ see all $c$ common exterior neighbours and a
further vertex in the core, a contradiction. Counting a marked vertex
of $Q$ gives at most
\[
 \frac{m}{q}\binom{c-2}{q-1}
 =\frac mc\binom cq\frac{c-q}{c-1}
\]
choices of $Q$, including zero when $q=c$. For each we have at most
$\binom c\ell$ choices of $T$. This suffices since $q\ge2$ and $\ell\le c$.
\end{proof}

The weights $\binom c\ell\binom c{a-\ell}$ sum to $\binom{2c}{a}$
by Vandermonde's identity and their weighted mean of $\ell$ is $a/2$
by symmetry. As $a/2-1\ge c/2$, Lemma~\ref{lem:loss} bounds the correction by
\[
 \frac mc\binom{2c}a\left(1-\frac1{2(c-1)}\right).
\]
Take instead $F$ independent, and use $\lfloor m/(2c)\rfloor$ disjoint
$K_{c,c}$'s and isolates in $H$. This is admissible by
Lemma~\ref{lem:mixed}. Each side of a component together with the core
supplies $\binom{2c}{a}$ distinct $a$-sets, since $a>c$ forces each
to meet both pieces. This construction falls short of
$(m/c)\binom{2c}a$ by less than $2\binom{2c}a$.
As $m\ge4c^2-c>4c(c-1)$, it strictly beats every nonempty $F$.

\subsection{Classes of equal neighbourhoods}

For independent $C$, any $H$ with $\Delta(H)\le c$ is allowed.
A set of $c+1$ vertices meeting both pieces has all its common neighbours
in $X$ and at most $c$ of them. If the set lies in $X$, no vertex in $H$
can see all of it. For the correction, \eqref{eq:level} demands
$d_H(Q)=c$. This means that the vertices in $Q$ have degree $c$ and
the same open neighbourhood in $H$. Each such class of size $h$ gives
$f(h)=\binom{c+h}a$ copies. Indeed $h\le c$ by the degree bound at a
common neighbour, and each of these $a$-sets includes vertices from
both the core and that class.

We now maximize the sum of $f(h)$ over classes of degree-$D$ vertices
with equal open neighbourhoods in an $N$-vertex graph of maximum
degree at most $D$, for $0\le D\le c$. The parameters $a,c$ in $f$
remain fixed. We show that the answer is \eqref{eq:M}.

\begin{lemma}\label{lem:rec}
The class sum has maximum $M(N,D)$. The following constructions attain it
for all $c+2\le a\le2c$ at once.
\begin{enumerate}
\item If $D=0$ or $N\le D$, take the edgeless graph.
\item If $D<N<2D$, join an independent $(N-D)$-set to the graph
constructed for $(D,2D-N)$.
\item If $0<2D\le N$, take $\lfloor N/(2D)\rfloor$ disjoint $K_{D,D}$'s
and the graph constructed for $(N\bmod 2D,D)$.
\end{enumerate}
For $D\ge a-c$ the last case forces this many $K_{D,D}$ components
in every maximizer.
\end{lemma}
\begin{proof}
For $D=0$ there is a single class if $N>0$, and $f(0)=0$ covers the
empty graph. For $0<D$ and $N\le D$ there are no vertices of degree $D$.
Otherwise each class is independent, has $D$ neighbours disjoint from
it and has size at most $D$ by looking at a neighbour. Put $h_0=a-c\ge2$.
If $\min(D,N-D)<h_0$, the maximum is zero and the stated constructions
attain it. The recurrence also gives zero in this case, as the new
allowed class size in the dense step is at most $N-D$ and in the sparse
step is at most $D$.

For $h\ge1$ the ratio $f(h)/h$ is nondecreasing. This follows from
$f(h)=0$ below $h_0$ and
\[
 f(h-1)=\frac{h-h_0}{c+h}f(h)\qquad(h\ge h_0).
\]
Suppose first that $D<N<2D$ and $u=N-D\ge h_0$.
A class of size $u$ forces the join in the second case. The remaining
vertices lose those same $u$ neighbours, so their degree-$D$ classes
correspond exactly to degree-$(D-u)$ classes in the remainder. Conversely
the join realizes this sum, since no vertex adjacent to the whole removed
class can be a member of it. With no class of size $u$, the entire sum
is at most
\[
 N\frac{f(u-1)}{u-1}\le
 (c+u)\frac{f(u-1)}{u-1}=\frac{u-h_0}{u-1}f(u)<f(u).
\]
This proves the dense step.

Finally suppose $N\ge2D$ and $D\ge h_0$. A class of size $D$ forces a
component $K_{D,D}$, since all $D$ common neighbours have exhausted
their degrees. Such a component contributes two classes of size $D$.
If there are $k\ge1$ fewer such components than $\lfloor N/(2D)\rfloor$,
remove all of them. Fewer than $2D(k+1)$ vertices remain and each class
has size at most $D-1$. The residual sum is at most
\[
 2D(k+1)\frac{f(D-1)}{D-1}
 \le (k+1)\frac{D-h_0}{D-1}f(D)<2k f(D).
\]
Thus $k$ further components and isolates give a strict improvement.
Classes from distinct components cannot have the same nonempty open
neighbourhood. This proves the last step and completes the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:square}]
The exclusion of an internal core edge and Lemma~\ref{lem:rec} with
$(N,D)=(m,c)$ prove the theorem. For $a=2c$ only classes of size $c$
contribute. For $a=2c-1$, a residue can contribute only if $v=2c-1$,
when the dense step adds $f(c-1)=1$ and leaves maximum degree one.
This gives the two formulas following the theorem. For $c=4$, $a=6$,
$v=6$, the dense step joins an independent pair to a $K_{2,2}$ and gives
$f(2)+2f(2)=3$.
\end{proof}

\section{The first exception at every order}\label{sec:example}

We prove Theorem~\ref{th:all}. Let $G$ be $K_{4,6}$-free.
There is nothing to prove below order ten. For $n\ge10$ write
$B_T=N(T)$ for the neighbourhood of a triple $T$,
$m=\max_T d_T$ and $F_k=|\{T:d_T\ge k\}|$.
At order ten any counted
copy gives a core. At every order a core suffices by Section~\ref{sec:threshold}.
It remains to prove that
\begin{equation}\label{eq:goal}
 7\le m\le n-4\quad\Longrightarrow\quad\N(G)<\binom{n-3}7 .
\end{equation}
For $n\ge34$, condition \eqref{eq:half} reduces to
\[
 n(n-1)(n-2)<2(n-9)(n-8)(n-6).
\]
With $x=n-34$, the right side minus the left is $x^3+59x^2+890x+496$.
We treat the remaining orders by packing neighbourhoods.

\subsection{Two triples and three bounds on a level}

\begin{lemma}\label{lem:coupled}
For distinct triples $T,U$ we have $d_T+d_U\le n+3$.
\end{lemma}
\begin{proof}
Let $p=|T\cap U|$, $y=|B_T\cap B_U|$, $q=|T\cap B_U|$ and
$q'=|U\cap B_T|$. We have $y\le5$ and $q,q'\le3-p$.
Partition $B_U$ according to $T$, $B_T$ and the complement of their
union to get $d_T+d_U\le n-3+y+q$. Interchanging the triples gives
the same bound with $q'$. A violation therefore requires
$y+q\ge7$ and $y+q'\ge7$, in particular $y\ge4$.
Four common neighbours see all of $T\cup U$, so $p\ge1$.
This forces $p=1$, $y=5$ and $q=q'=2$. Now the four vertices of
$(T\cap B_U)\cup(U\cap B_T)$ see all five common neighbours and the
shared vertex of $T,U$. This is forbidden.
\end{proof}

For $k\ge7$ let $P(v,k)$ be the following bound for the number of
subsets of a set of size at most $v$, each of size at least $k$ and
with pairwise intersections of size at most five. Use the first
applicable line.
\begin{equation}\label{eq:packing}
 P(v,k)=
 \begin{cases}
  0 & v<k,\\
  1 & v<2k-5,\\
  \left\lfloor v(k-5)/(k^2-5v)\right\rfloor & k^2>5v,\\
  \left\lfloor\binom v6/\binom k6\right\rfloor & \text{otherwise}.
 \end{cases}
\end{equation}
The first two bounds follow by taking one or two sets. For the third,
shrink each set to size $k$. For $M$ sets the sum of squares of the
point multiplicities lies between $(kM)^2/v$ and $kM+5M(M-1)$.
The last bound counts disjoint families of six-subsets.

For a pair $L'$ write $D_{L'}=|N(L')|$. At most
$\min\{n-2,P(D_{L'},k)\}$ triples containing it contribute to $F_k$.
Selecting four neighbours first gives
\begin{equation}\label{eq:pair}
 \sum_{|L'|=2}\binom{D_{L'}}4\le\binom52\binom n4 .
\end{equation}
For each pair with positive incidence, bound its incidence divided by
$\binom{D_{L'}}4$ by the largest such ratio allowed by the packing bound.
Apply \eqref{eq:pair}, divide by three since each triple uses three pairs,
and round down. The floor commutes with a finite maximum. For $7\le k\le m$,
\begin{equation}\label{eq:I}
 F_k\le I_k=\max_{k\le D\le n-2}
 \floor{\frac{10\binom n4\min\{n-2,P(D,k)\}}{3\binom D4}} .
\end{equation}

For a second estimate, a vertex $x$ outside a triple $T$ has at most
five neighbours in $B_T$, by considering $T\cup\{x\}$. Thus
$\deg(x)\le n-d_T+5$. If at least two vertices are common to all
triples of level $k$, all their neighbourhoods avoid these two vertices
and $F_k\le P(n-2,k)$. If $h\in\{0,1\}$ vertices are common, every other
vertex has degree at most $n-k+5$ and is in at most $P(n-k+5,k)$ triples
at that level. Counting incidences at the $n-h$ other vertices and using
$(n-h)/(3-h)\le(n-1)/2$ gives
\begin{equation}\label{eq:J}
 F_k\le J_k=\max\left\{
 \floor{\frac{(n-1)P(n-k+5,k)}2}, P(n-2,k)\right\}.
\end{equation}
Finally fix $T_0$ with $d_{T_0}=m$. Each other triple uses a vertex
outside $T_0$, giving
\begin{equation}\label{eq:other}
 F_k-1\le (n-3)P(n-m+5,k).
\end{equation}

\subsection{Orders fourteen through thirty-three}

For each $T\ne T_0$ use $\binom{d_T}7=\sum_{k=7}^{d_T}\binom{k-1}6$
and Lemma~\ref{lem:coupled}. Equations \eqref{eq:I}--\eqref{eq:other} give
\begin{equation}\label{eq:cert}
 \N(G)\le
 \binom m7+
 \sum_{k=7}^{\min(m,n+3-m)}\binom{k-1}6
 \min\{I_k-1,J_k-1,(n-3)P(n-m+5,k)\}.
\end{equation}
For reproducibility we give the integer calculation. The maximum of the
right side over $7\le m\le n-4$ is as follows.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$n$ &14&15&16&17&18&19\\
\midrule
Maximum bound &323&736&1426&2547&4333&7212\\
$\binom{n-3}7$ &330&792&1716&3432&6435&11440\\
\bottomrule
\end{tabular}
\end{center}
For $20\le n\le33$ the maximum is $\binom{n-4}7+4(n-3)<\binom{n-3}7$.
The following pseudocode uses integer division in \eqref{eq:packing},
\eqref{eq:I} and \eqref{eq:J}. There are 270 scalar comparisons, with
no enumeration of graphs.
\begin{quote}\small
\begin{tabbing}
\quad\=\quad\=\quad\=\kill
\textbf{for} $n=14,\ldots,33$ \textbf{do}\\
\> \textbf{for} $m=7,\ldots,n-4$ \textbf{do}\\
\>\> $A\gets\binom m7$\\
\>\> \textbf{for} $k=7,\ldots,\min(m,n+3-m)$ \textbf{do}\\
\>\>\> $A\gets A+\binom{k-1}6\min(I_k-1,J_k-1,(n-3)P(n-m+5,k))$\\
\>\> \textbf{check} $A<\binom{n-3}7$
\end{tabbing}
\end{quote}
The formal proof reduces all 270 comparisons in the Lean kernel.
The accompanying \code{verify.py} recomputes them independently.

\subsection{Orders eleven through thirteen}

Call a triple \emph{active} if $d_T\ge7$. If an active triple contains
$x$ and omits $y$, then $y$ misses at least two of its common neighbours,
all adjacent to $x$. Hence
\begin{equation}\label{eq:gap}
 D_{\{x,y\}}\le\deg(x)-2 .
\end{equation}
Two distinct active triples have at least nine vertices in the union of their
neighbourhoods. Consequently a pair occurring in at least two active
triples has codegree at least nine. If a collection of such pairs has
the property that the two endpoints of each pair always occur together
in active triples, it forms a matching. Indeed, two pairs sharing a
vertex would force a unique triple through that vertex.

\paragraph{A common vertex.}
If at least two vertices are common to all active triples, then
$F_7\le P(9,7)=4$ at order eleven and $F_7\le10$ at order twelve by
counting the choice of third vertex. If exactly one vertex $x$ is common,
then each $y\ne x$ is omitted somewhere. Equation~\eqref{eq:gap} gives
$D_{\{x,y\}}\le n-3$. Counting the two other vertices of each triple
yields $2F_7\le(n-1)P(n-3,7)$, giving $F_7\le5$ at order eleven and
$F_7\le22$ at order twelve. At order thirteen a common vertex gives
$F_7\le\binom{12}{2}=66$ and \eqref{eq:J} gives $F_8\le6$.

These estimates imply \eqref{eq:goal}. At order eleven each active
triple contributes one. At order twelve at most one can have eight
neighbours, by Lemma~\ref{lem:coupled}, so the count is at most
$22+7<36$. At order thirteen, if $m=9$ all other triples have at most
seven neighbours, giving at most $66+35<120$ copies. For $m\le8$ the
bound is $66+7\cdot6<120$.

\paragraph{No common vertex, order thirteen.}
Every degree is at most eleven. Call a pair heavy if it occurs at least
twice among active triples and its codegree is at least ten. By
\eqref{eq:gap} its endpoints always occur together. There are at most
six heavy pairs. Write $H_{L'}$ for the number of active triples using
a pair $L'$. We claim
\[
 126H_{L'}\le 4\binom{D_{L'}}4+546\,\mathbf{1}_{L'\text{ heavy}}.
\]
For $D_{L'}<7$ the left side is zero. For $D_{L'}=7,8,9$ use the
respective packing bounds $1,1,4$. For larger codegrees the left side
is at most $126$ unless the pair is heavy, and in all cases
$126\cdot11=4\binom{10}{4}+546$ suffices. Summing and applying
\eqref{eq:pair} gives
\[
 378F_7\le4\cdot7150+546\cdot6,\qquad F_7\le84 .
\]
If the triples at level eight have a common vertex, its degree is at
most eleven and $F_8\le P(11,8)=3$. Otherwise each vertex has degree
at most ten and occurs in at most $P(10,8)=1$ such triple, giving
$F_8\le4$. We obtain at most $84+35=119$ copies for $m=9$ and at most
$84+7\cdot4=112$ for $m\le8$.

\paragraph{No common vertex, order twelve.}
Every degree is at most ten. The pairs occurring at least twice among
active triples form a matching by \eqref{eq:gap}. If there are $h$ of
these, an active triple containing one must take its third vertex from
the $12-2h$ unmatched vertices. The remaining triples use three unmatched
vertices and no pair twice. Therefore
\[
 F_7\le h(12-2h)+\tfrac13\binom{12-2h}2<26
 \qquad(0\le h\le6).
\]
At most seven further copies arise from level eight. This is less than
the baseline $36$.

\paragraph{No common vertex, order eleven.}
Every degree is at most nine. Call a vertex repeated if it occurs
in two or more active triples. It has degree nine and occurs at most
$P(9,7)=4$ times. With at most three repeated vertices there are at
most $11+3\cdot3=20$ incidences, so assume at least four are repeated.
At most seven vertices can then be used only once.

An active triple whose three pairs have codegrees at most seven contains
at most one repeated vertex. Indeed, two such vertices $x,y$ of degree
nine have neighbourhoods covering all eleven vertices. Thus they are
adjacent and one of them, say $x$, sees the third vertex $z$. This gives
an eighth common neighbour $x$ of $y,z$, in addition to the seven
neighbours of the triple.

If some pair has codegree nine, its endpoints always occur together
by \eqref{eq:gap}. At most four active triples contain this pair.
Every disjoint pair has codegree at most seven, since its neighbourhood
meets that of the first pair in at most five points. Each remaining
active triple therefore needs at least two vertices used only once.
This gives at most $4+\lfloor7/2\rfloor=7$ triples. Finally, if all
codegrees are at most eight, a repeated vertex has codegree at most
seven with every other vertex. Otherwise \eqref{eq:gap} forces both
vertices to occur together in at least two triples, giving codegree at
least nine. If a triple had two repeated vertices, every pair in it would
contain a repeated vertex and have codegree at most seven, contrary to
the preceding observation. Thus each active triple uses at least two vertices
used only once. In particular there are fewer than eight triples, proving
\eqref{eq:goal} and completing Theorem~\ref{th:all}.
\hfill$\square$

\section{The exact correction for large forbidden parts}\label{sec:long}

In this section $b,d,a,n$ satisfy the hypotheses of
Theorem~\ref{th:long}. Put
\[
 D=b+d,\quad u=D-a,\quad F_j=\binom{D-j}a,\qquad
 d=kb+\lambda,\quad km=d\alpha+R,
\]
where $0\le\lambda<b$ and $0\le R<d$. In particular $k\ge2$,
$0\le u\le b-2$ and $m>2bd$. Take $x=\alpha$ unless
$k\alpha$ is odd and either $\lambda=0$ or $R<b$.
In these latter cases take $x=\alpha-1$.

\subsection{The rule for the remainder}

The first contribution beyond the complete cut will be $xF_0$.
More precisely, we claim that
\begin{equation}\label{eq:long}
 E(n,b,a,t)=\binom ma+xF_0+V .
\end{equation}
\begin{enumerate}
\item If $x=\alpha$, take $V=F_{d-R}$ when $k(\alpha+1)$ is even
and $d-R\le\lambda$. Otherwise take $V=0$.
\item If $x=\alpha-1$ and $\lambda=0$, write $m=b\alpha+\sigma$ and
take $V=F_{b-\sigma}$, with $0\le \sigma<b$.
\item If $x=\alpha-1$ and $\lambda>0$, put $B=b+\lambda$ and
$L=B+R$. Take a graph $M$ on $L$ vertices partitioned into $G,T$,
where $b\le |G|\le B$ and $T$ is independent. Require $\Delta(M)\le B$
and at most $\lambda$ common neighbours in $M$ for every $b+1$
vertices of $G$. Then
\begin{equation}\label{eq:residual}
 V=\max_{M,G}\ \sum_{Q\in\binom G b} F_{B-|N_M(Q)|}.
\end{equation}
\end{enumerate}
Recall that $F_j=0$ for $j>u$. In the third case $R<b$, so $L\le3b-2$.
Increasing $m$ by $2d/\gcd(k,d)$ preserves $R$ and the parity of
$\alpha$, as well as $\sigma$ when $\lambda=0$. Thus~\eqref{eq:long}
gives the asserted period.

Every deficit $B-|N_M(Q)|$ in~\eqref{eq:residual} is at least $b-R$,
since $N_M(Q)$ avoids $Q$. The complete cut with $|G|=b$ supplies
$F_{b-R}$. If $2u<b$ this is optimal. Indeed two positive summands
would share a vertex since $|G|<2b$. Their two neighbourhoods inside
the neighbourhood of this vertex would intersect in at least
$B-2u>\lambda$ vertices.

A second simplification applies when $\lambda<a-d$. Write $w=a-d$
and $s=|G|-b\le\lambda$. We may assume $R\ge w$, since otherwise
the correction in~\eqref{eq:residual} vanishes. Write the common
degree of a contributing $Q$ in $M$ as $\lambda+e$, where
$w\le e\le R$. At least $\lambda+e-s$ common neighbours lie in $T$.
No $(\lambda+1)$-subset of $T$ can be common to two distinct
contributing sets. The fraction of these subsets used by $Q$ is at least
\[
 \frac{\binom{\lambda+e-s}{\lambda+1}}
      {\binom{\lambda+R-s}{\lambda+1}}
 \ \ge\ \frac{\binom{d+e}a}{\binom{d+R}a}
 =\frac{F_{b-e}}{F_{b-R}} .
\]
Indeed, decreasing $R$ to $e$ one step at a time, compare the ratios
$(i-s-1)/(\lambda+i-s)$ and $(i-w)/(d+i)$ at each step $i$.
The inequality uses $s<w$. Summation gives $V=F_{b-R}$ here too.

The example in the introduction has $d=14$, $k=3$, $\alpha=29$,
$\lambda=R=2$ and $u=2$. Here $L=8$ and a positive summand must
come from a four-set joined to every vertex outside it. It is a
union of components of the complement of $M$, each of size at least
two by the degree bound. At most three components fit in $G$, so at
most three unions have size four. For equality use $K_{2,2,2,2}$ with
three of its parts in $G$. Five vertices of $G$ meet all three parts,
as required. The correction is $28\binom{18}{16}+3=4287$.

We prove~\eqref{eq:long} in two steps. First we locate $x$ classes
of twins in every optimizer, assuming the lower bound $xF_0$ on the
correction. We then show how the other vertices can contribute and
construct graphs giving equality in all cases. The construction is independent of the upper bound.

\subsection{Why the best classes must be present}

By Theorem~\ref{th:criterion} an optimizer has a complete cut with
core $C$ of size $b$ and exterior graph $H$ of order $m$ and maximum
degree at most $d$. A \emph{contributing set} is a $b$-set other than
$C$ with $D-j$ common neighbours for some $0\le j\le u$. Call $j$ its
deficit. Its contribution is $F_j$.

A set of deficit zero is \emph{full}. It consists of $b$ vertices in
$H$ of degree $d$ with the same open neighbourhood in $H$. Indeed
the total neighbourhood of any exterior vertex has size at most $D$,
and a set containing a core vertex misses that vertex. No further
vertex in $H$ can share this neighbourhood. Thus full sets are disjoint
independent classes. Even one forces $C$ to be independent, since a
full set together with one endpoint of a core edge would have the
other endpoint and $d$ exterior vertices as common neighbours.

Let $f$ count the full sets. Between any two of them all edges or
none are present. If class $i$ meets $\ell_i$ other classes it needs
$d-b\ell_i$ further neighbours. Each of the $m-bf$ remaining vertices
meets at most $k$ full classes. Since $\sum_i\ell_i$ is even and
$\ell_i\le k$, we obtain
\begin{equation}\label{eq:budget}
 k(m-bf)\ge \lambda f+b(kf\bmod 2),\qquad
 df+b(kf\bmod2)\le km .
\end{equation}
This gives $f\le\alpha$, with equality impossible if $k\alpha$ is
odd and $R<b$. If $\lambda=0$ and $f=\alpha$ there are fewer than
$b$ remaining vertices. Each $d-b\ell_i$ must vanish as a multiple
of $b$, so $k\alpha$ is even. Thus $f\le x$.

\paragraph{A packing estimate.}
Smaller contributions could conceivably make up for a missing full
class. To bound their total, fix a vertex in several contributing
sets and record which neighbours each set misses. For an exterior
vertex, pad its neighbourhood with dummy points to size $D$. A set
of deficit $j$ misses $j$ points. Two distinct sets miss at least
$b$ points between them, since together they have at most $d$ common
neighbours.

We use this observation twice, with different universe sizes $P$.
In any family of omissions of sizes at most $b-2$ whose pairwise
unions have size at least $b$, at most one has size below $b/2$.
An omission of size one excludes every other omission. For
$j\ge\lceil b/2\rceil$ put $r=b-j-1\ge1$. Each $(j-r)$-subset is in
at most one omission of size $j$, since $j-r=2j-b+1$. The number
of omissions of size $j$ is therefore at most
\begin{equation}\label{eq:omissions}
 \frac{\binom P{j-r}}{\binom j{j-r}}
 =\frac{\binom Pj}{\binom{P-j+r}r}.
\end{equation}

\paragraph{There is a full set.}
Suppose $f=0$. Share each contribution equally among its exterior
vertices. There are at least $b-j$ of these, since every member in
$C$ is missed. Put $\beta=b/D$ and $c=d/D$. In units of $F_0/b$
each share is at most
\begin{equation}\label{eq:shares}
 \frac b{b-j}\frac{F_j}{F_0}
 =\frac b{b-j}\frac{\binom uj}{\binom Dj}\le \beta^j.
\end{equation}
Indeed $u\le b-2$ and $b\binom{b-2}j/(b-j)\le\binom bj$.

At a fixed exterior vertex, use~\eqref{eq:omissions} with $P=D$
for the terms with $j\ge\lceil b/2\rceil$. Together these have
normalized share at most
\[
 \sum_{r=1}^{\lfloor b/2\rfloor-1}
 \frac b{r+1}\frac{\binom{b-2}{r-1}}{\binom{d+2r+1}r}
 \le \frac bd\sum_{r\ge1}\frac r{r+1}2^{1-r}
 \le \frac{4b}{3d}.
\]
Here the ratio of binomial coefficients is at most
$(r/d)(b/d)^{r-1}$ by comparing factors, and the first two terms
and the tail of the series give at most $1/2+1/3+1/2$.
Unless a single omission of size one accounts for the whole share,
we can add at most $\beta^2\le 2b/(9d)$. Thus the correction is at
most $14mF_0/(9d)$. For $b\ge3$ this is less than $xF_0$, since
$x>km/d-2$ gives $xd/m>k-1/b\ge5/3$. For $b=2$ there are no positive
deficits. This proves $f>0$ in view of the construction below.

\paragraph{The cost of a missing class.}
Now $C$ is independent. A set meeting both parts of the cut has at
most $d$ common neighbours, so each contributing set lies in $H$.
Call those with positive deficit \emph{partial}. They are disjoint
from all full sets by the union property of omissions. A partial set
of deficit $j$ has $d-j$ common neighbours in $H$.

For each directed edge $v\to z$ of $H$, sum
\[
 W_j=\frac d{d-j}\frac{F_j}{F_0}
\]
over partial sets containing $v$ and having $z$ as a common neighbour.
We claim that this sum is at most $\beta$. The factor $d/(d-j)$
will compensate for the loss of $j$ neighbours when we sum over
directed edges. It is at most $b/(b-j)$, so~\eqref{eq:shares}
bounds $W_j$ by $\beta^j$.

The omissions now lie in a set of size $d-1$. Indeed we may discard
$C$ and $z$ from the padded neighbourhood of $v$, since they are
common neighbours of every set counted. We have
\[
 \binom{d-1}jW_j=\frac{\binom dj}{\binom Dj}\binom uj
 \le c^j\binom{b-2}j .
\]
By~\eqref{eq:omissions}, terms with $j\ge\lceil b/2\rceil$ have
sum at most
\begin{equation}\label{eq:high}
 \sum_{r=1}^{\lfloor b/2\rfloor-1}
 c^{b-1-r}\frac{\binom{b-2}{r-1}}{\binom{d-b+2r}r}
 \le c^{\lceil b/2\rceil}\frac{d-b+2}{(d-2b+4)^2}
 \le\beta c .
\end{equation}
For the first step put $A=d-b+2$. The ratio of binomial coefficients
is at most $(r/A)((b-2)/A)^{r-1}$. Sum the differentiated geometric
series. For the last step it suffices to treat $b\ge4$. By Bernoulli's
inequality $c^{1-\lceil b/2\rceil}\ge 1+b(b-2)/(2d)$. To see that
this is at least $(d+b)(d-b+2)/(b(d-2b+4)^2)$, clear denominators
by multiplying the difference by $db(d-2b+4)^2$. In increasing
powers of $d-2b$ the coefficients are
\[
 2b^2(b+2),\quad 4b^3-3b^2+6b,\quad b^3/2+b^2+2b-2,\quad b-1.
\]
All are positive. Unless a size one omission occurs alone, the other
terms add at most $\beta^2$. Since $\beta^2+\beta c=\beta$ this
proves the claim.

For $z\in H$ let $l_z$ count the adjacent full classes.
At most $d-bl_z$ incoming edges can carry a positive weight. None
can do so when $l_z=k$, since the remaining $\lambda<b$ neighbours
cannot contain a partial set. In either case there are at most
$(b+\lambda)(k-l_z)$ such edges. We have $\sum_z l_z=df$.
Each partial set has total weight $b(d-j)W_j=bdF_j/F_0$. Thus
\[
 \sum_{\rm partial}\frac{F_j}{F_0}\le
 \frac{b+\lambda}{D}\left(\frac{km}{d}-f\right).
\]
If $h=x-f\ge1$ this is strictly below $h$. For $x=\alpha$ the
bound is less than $(h+1)/2$ since $2(b+\lambda)<D$. For
$x=\alpha-1$ we have $k\ge3$. If $\lambda=0$ the bound is less
than $(h+2)/4$. Otherwise $R<b$ and it is less than
$2(h+4/3)/5$. In all cases the correction would be less than
$xF_0$. This proves $f=x$.

\subsection{Locating the remaining contributions}

Let $Z$ consist of the $m-bx$ exterior vertices outside the full sets.
Each partial set $Q$ lies in $Z$. It is joined completely or not at all
to each full class. Indeed every vertex of $Q$ meets a class completely
or not at all. A disagreement would give a member of $Q$ at least $b$
neighbours besides the $d-j$ common neighbours, impossible since $j<b$.

Any two partial sets intersect. For $\lambda=0$ this follows from
$|Z|<2b$. Otherwise two disjoint partial sets together with the full
classes would give
\[
 2(d-u)\le km-dx
\]
by counting incidences with their exterior common neighbours. A vertex
meets at most $k$ disjoint $b$-sets completely. The right side is
less than $d$ when $x=\alpha$, and less than $d+b$ when $x=\alpha-1$,
in which case $d\ge3b$. Both contradict $u\le b-2$.
Consequently the list $P$ of full classes adjacent to a partial set
is the same for all partial sets.

Suppose there is a partial set $Q$ of deficit $j$, and put
$p=x+1$, $\ell=|P|$. Form the graph on $Q$ and the $x$ full classes
in which two sets are adjacent if they are joined completely. Let
$e$ be the sum of the deficits of the $p$ degrees from $k$. Counting
as in~\eqref{eq:budget}, we have
\begin{equation}\label{eq:another}
 dp-j+be\le km,\qquad e\equiv kp\pmod2,\qquad e\ge k-\ell .
\end{equation}
Indeed the sum of the exterior common degrees is $dp-j$. Of these
incidences $b(kp-e)$ come from the $p$ sets themselves, and at most
$k(m-bp)$ come from outside.

If $x=\alpha$, this forces $e=0$ and $kp$ even, giving
$d-R\le j\le\lambda$. The upper bound follows from $\ell=k$.
There is only one partial set since $b+1$ vertices seeing all $k$
classes would have at least $kb>d-b$ exterior common neighbours.
This proves the upper bound in the first case.

Suppose $x=\alpha-1$ and $\lambda=0$. Now $|Z|=b+\sigma<2b$, and each
full class meets zero or $b$ vertices of $Z$, since the number is
a multiple of $b$. We have $\ell\le k-1$ as $d-j<kb$, and $Q$ has
at most $\sigma$ common neighbours in $Z$. Thus $\ell=k-1$ and $j\ge b-\sigma$.
One full class in $P$ already determines $Q$ as its neighbours in
$Z$. This proves the second case.

Finally suppose $x=\alpha-1$ and $\lambda>0$. Then $kp$ is odd and
$be\le R+j<2b$. Hence $e=1$, $\ell\ge k-1$ and $j\ge b-R$.
If $\ell=k$ the single partial set is covered by the lower estimate
$V\ge F_{b-R}$. For $\ell=k-1$ let $G$ consist of those vertices in
$Z$ whose full neighbours are exactly the classes of $P$, and let
$U=\{z\in Z:l_z<k\}$. All partial sets are contained in $G\subseteq U$.
In the graph used in~\eqref{eq:another} the entire deficit is at $Q$.
Deleting $Q$ leaves $k-1$ labels of degree $k-1$ and all others of
degree $k$. Each class in $P$ therefore meets exactly $B=b+\lambda$
vertices of $Z$. It follows that $b\le|G|\le B$ and
\[
 |U|\le \sum_{z\in Z}(k-l_z)= k(m-bx)-\lambda x-b(k-1)
 = B+R=L .
\]
A common neighbour in $Z$ of any partial set lies in $U$, since a
vertex meeting $k$ full classes has fewer than $b$ remaining neighbours.
Restrict $H$ to $U$, keep the edges incident with $G$ and pad with
isolated vertices to size $L$. This gives an admissible $M$ for
\eqref{eq:residual}. In fact vertices of $G$ already see $(k-1)b$
vertices in full classes, and the others only meet $G$ in $M$.
The same $(k-1)b$ neighbours bound the common degree in $M$ of
any $b+1$ members of $G$ by $d-b-(k-1)b=\lambda$. Each partial set
now has deficit $B-|N_M(Q)|$, giving the last upper bound.
\subsection{Attaining the bound with at most one partial set}

We first construct a graph giving at least $xF_0$ in every case.
If the first or second rule prescribes a positive $V=F_j$, we
include that term in the same construction. Use $p=x$ classes of
size $b$ for the basic bound and $p=x+1$ for the extra term.
In the latter case designate one class to have exterior degree
$d-\delta$ with $\delta=j$, and otherwise put $\delta=0$. All
other classes have exterior degree $d$. The $y=m-bp$ vertices
outside the classes in $H$ form an independent set $Z$.

Construct a graph $J$ on the $p$ class
labels, joining the corresponding classes completely along its edges.
There will be no edges inside a class.

We have $p\ge2bk-1\ge4k-1$ since $m>2bd$. Place the labels
$0,\ldots,p-1$ around a circle. Join each to its
$h=\lfloor k/2\rfloor$ nearest labels in either direction. For odd
$k$ add a matching. If $p$ is even, match antipodal labels. If $p$
is odd, match $i$ with $i+(p-1)/2$ for $1\le i\le(p-1)/2$, leaving
zero unmatched. All degrees are $k$, except for the unmatched label
of degree $k-1$ when $kp$ is odd.

The degree-$k$ labels have distinct open neighbourhoods in $J$.
The $2h$ near neighbours determine the centre by the unique gap of
length two in their circular order. The other gaps have length one
or $p-2h>2$. For odd $k$ we can first recognize and discard the
matched neighbour. Its cyclic distance from each near neighbour is
at least $\lfloor p/2\rfloor-h>k$, while the near neighbours have
pairwise distance at most $2h\le k$.

\paragraph{Filling the boxes.}
Give each vertex of $Z$ a box of capacity $k$. Put a label in its
box to join the vertex to the corresponding class. We require
$\lambda$ occurrences of each label, with the following adjustments.
If $kp$ is odd, label zero needs $b$ more occurrences. If $\delta>0$,
the extra class needs $\delta$ fewer. Use label zero for that class
when $kp$ is odd, and label one otherwise. The total is
\[
  p\lambda+b(kp\bmod2)-\delta\le ky
\]
since this inequality is equivalent to $dp-\delta+b(kp\bmod2)\le km$.
For $p=x$ it follows from the definition of $x$. For $p=x+1$
the two rules give equality in the first case and
$dp-\delta+b=dp+\sigma\le km$ in the second. When $p=x+1$ and $kp$ is even we are
in the first case of the rule, so $\delta\le\lambda$.

For $kp$ odd, first put label zero into $\lambda+b-\delta$ different
boxes. If $\lambda=0$, this number is $\sigma=y$. For $\lambda>0$ we have
$p\le\alpha$ and $y\ge\lambda m/d\ge 2b\lambda\ge\lambda+b$.
Now read the other labels in cyclic order $\lambda$ times, filling
the remaining places one box at a time. For $kp$ even, read all labels
$\lambda$ times, skipping label one in the last $\delta$ rounds.
Use ordinary cyclic order if $k$ is odd. If $k$ is even, set
$w=\lceil p/2\rceil$ and interleave the two halves in the order
\[
 0,w,\ 1,w+1,\ 2,w+2,\ \ldots
\]
with the last label of the first half placed at the end if $p$ is odd.

A label occurs at most once in a box, since successive occurrences
in the list are at least $p-1$ places apart and zero, when inserted
separately, is absent from the list. We claim that no box equals
the neighbourhood of a degree-$k$ label in $J$.

For odd $k$ the labels taken from the cyclic list for a single
box have pairwise distance at most $k$. If zero is unmatched,
discard it from the box and the putative neighbourhood.
The latter still contains the matched neighbour and at least one near
neighbour, whose distance exceeds $k$.

For even $k$ consecutive labels in the interleaved list have cyclic
distance at least $\lfloor(p-1)/2\rfloor>k$, with only two possible
exceptions. The step from $p-1$ to zero when $p$ is even and the
step from $w$ to $w+1$ when one is skipped both have distance one.
Two exceptional steps never occur consecutively. If $k\ge4$ a full
box therefore contains two labels at distance greater than $k$.
For $k=2$ the two labels in a full box are never at distance two,
whereas the two neighbours in $J$ always are. This proves the claim.

\paragraph{Checking the forbidden graph.}
In $H$ the class vertices now have the prescribed degrees $d$ or
$d-\delta$, and vertices in $Z$ have degree at most $bk$.
Join $H$ to an independent core of size $b$. Every $(b+1)$-set meeting
the core has at most $d$ common neighbours. For a wholly exterior set
we must bound its exterior common neighbourhood by $d-b$.

Two distinct classes have at most $k-1$ common neighbouring classes
and at most $\lambda$ common neighbours in $Z$, since at most one
label is unmatched. A class and a member of $Z$ have at most $k-1$
common neighbouring classes by the box property and no common
neighbour in $Z$. Finally, $b+1$ members of $Z$ cannot all meet
the same $k$ classes, since at least one of these meets at most
$\lambda<b$ members of $Z$. Each class has size $b$, so these cases
exhaust the possibilities. The desired bound follows from
$(k-1)b+\lambda=d-b$. Counting the prescribed classes
gives the required lower bound.

\subsection{Inserting the graph that gives the last correction}

It remains to attain~\eqref{eq:residual} when $V>0$. Here $k$ and
$p=\alpha$ are odd, $\lambda>0$ and $R<b$. Since $b-R\le u\le b-2$
we have $R\ge2$ and $b\ge3$. Choose a maximizing $M$ with partition
$G,T$. The issue is to give all vertices of $G$ exactly the same
$k-1$ neighbouring classes without introducing a forbidden copy.

Use the cyclic graph $J$ above on $p\ge 2bk$ labels, but delete the
unmatched label zero. Replace the surviving $p-1=x$ labels by classes
of size $b$ as before. The $k-1$ labels
$P=\{\pm1,\ldots,\pm h\}$, taken modulo $p$, have each lost one
neighbour. Call these labels special. Each needs $B$ neighbours
among the remaining $y=m-bx$ vertices of $Z$, and each other label
needs $\lambda$. We have room for $M$ since
\[
 y=b+(\lambda p+R)/k\ge b+2b\lambda\ge L.
\]
Place $M$ on $U\subseteq Z$ of size $L$ with no other edges inside $Z$.
Join each vertex of $G$ to all the classes of $P$.

Give each vertex of $T$ its own interval of $k-1$ consecutive
nonspecial labels. Take disjoint intervals using the last $(k-1)|T|$
entries of $h+1,\ldots,p-h-1$. Since $|T|\le\lambda+R\le2b-2$,
there remain at least $p-k-(k-1)(2b-2)\ge k+2b-2$ entries.

For the $y-L$ other vertices use boxes of $k$ labels. List $\lambda$
rounds in the cyclic order
\[
 p-h,\ldots,p-1,\ 1,\ldots,h,\ h+1,\ldots,p-h-1 .
\]
Keep the initial $k-1$ special labels only in the first $B-|G|$
rounds. In the last round omit the final segment already assigned to
$T$. The list has length
\[
 (k-1)B+(p-k)\lambda-(k-1)L=k(y-L),
\]
so it fills the boxes exactly. Each round contains at least $k+2b-2$
nonspecial labels. Thus a box crosses at most one boundary between
rounds. When the special labels are kept, the only possible gap
on its arc is at zero. Otherwise it can skip only the block
$P\cup\{0\}$ of $k$ positions.
The final omission creates no gap inside a box.
The arc has length at most $(k-1)+k=2k-1<p$, so its labels are
distinct. Since $|P|=k-1$, every box includes a nonspecial label.
This gives every class degree $d$ in $H$. Vertices in $U$ have
degree at most $(k-1)b+B=d$, and the others in $Z$ have degree $kb$.

Join to an independent core as before. We need only bound by $d-b$
the exterior common degree of $b+1$ vertices of $H$. In $J$ the
matched neighbour of any surviving label has distance at least
$\lfloor p/2\rfloor-h>2k$ from every near neighbour. After deletion
of zero at least one near neighbour remains. Further, no surviving
label has all of $P$ as neighbours. Since the cyclic diameter of $P$ is
at most $2h$, these would have to be its $2h$ near neighbours
in $J$, forcing centre zero by the unique gap of length two.

\begin{itemize}
\item Two distinct classes have at most $k-1$ common neighbouring
classes and at most $\lambda$ common neighbours in $Z$ unless both
are special. In that case their neighbourhoods in $J$ were distinct
and both lost zero. The bounds become $k-2$ and $B$.
\item A class and a member of $G$ have at most $k-2$ common labels
by the property of $P$, and at most $B$ common neighbours in $Z$.
A nonspecial class and a member of $T$ have bounds $k-1,\lambda$.
For a special class and a member of $T$ the bounds are $k-2,B$,
since the interval of $k-1$ labels has cyclic diameter $k-2$.
After zero is removed the special label retains a matched and a
near neighbour at distance greater than $2k$ from each other. A class and a member of $Z\setminus U$ have
bounds $k-1,0$, since the short arc of a box cannot contain both
a matched and a near neighbour.
\item Among $b+1$ vertices of $Z$, one outside $U$ rules out
common neighbours in $Z$. They cannot then share $k$ labels,
as every box includes a nonspecial one meeting only $\lambda<b$
vertices of $Z$. Inside $U$ two vertices of $T$, or one each of
$G,T$, have disjoint label sets and at most $B\le d-b$ common
neighbours in $Z$. For $b+1$ vertices of $G$ use the defining
condition on $M$ to obtain $(k-1)b+\lambda=d-b$ as an upper bound.
\end{itemize}
This proves admissibility. The $x$ classes are full. Each $b$-set
$Q$ in $G$ has $(k-1)b+|N_M(Q)|$ common neighbours in $H$,
so the terms in~\eqref{eq:residual} all occur. This proves
\eqref{eq:long} and Theorem~\ref{th:long}.\hfill$\square$

\section{Formal verification and scope}\label{sec:formal}

The accompanying project uses Lean 4.34.1 and Mathlib. Its scope is
Theorems~\ref{th:criterion}, \ref{th:all} and~\ref{th:square},
Corollary~\ref{th:gap} and their supporting lemmas.
Theorem~\ref{th:long} and Section~\ref{sec:long} are proved on paper only.
The file \code{Statements.lean} prints the key definitions and the
signatures of all 91 export targets, with the fourteen main statements
first. In the namespace \code{Bicliques}, the host graph is a
\code{SimpleGraph (Fin n)}. The forbidden graph is Mathlib's complete
bipartite graph, tested by the subgraph predicate \code{Free}.
The function \code{copies} counts ordered pairs of sets of the two
prescribed, different sizes. The adjacency requirement and absence
of loops imply disjointness. The set \code{attainable} records all
values and \code{IsGreatest} includes attainment.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Conclusion & Lean declaration in \code{Bicliques}\\
\midrule
Theorem~\ref{th:criterion} & \code{Gain.criterion}, \code{Gain.finite\_core}\\
Corollary~\ref{th:gap} & \code{Gain.discrepancy}, \code{Gain.infinite}\\
Theorem~\ref{th:all} & \code{Triple.all\_orders}, \code{Triple.extremal\_iff}\\
Finite inequalities \eqref{eq:cert} & \code{Triple.certified}\\
Theorem~\ref{th:square} & \code{Twin.exact\_value}, \code{Twin.simultaneous}\\
Structure and special cases & \code{Twin.structure\_of\_maximum}, \code{Twin.top},\\
& \code{Twin.next\_to\_top}\\
\bottomrule
\end{tabular}
\end{center}

The formal structure conclusion counts the two sides of each full
$K_{c,c}$ component by their common neighbourhoods. The degree bound
forces each such side to lie in a component of this form, as in
Lemma~\ref{lem:rec}. The finite inequality check in
\code{TripleCertificate.lean} uses \code{decide +kernel}. All public
theorems are checked for their axiom dependencies in \code{Checks.lean}.
The Python calculations are optional.

For $b+1<t\le 2b$, a general formula for the positive correction
remains open. It would also be interesting to determine
the smallest order forcing a complete cut as a function of the three
parameters, even for the square forbidden graph.

\paragraph{Use of AI.}
AI was used extensively for mathematical exploration, proof development,
literature searches, critical review, formalization, computation and writing.

\end{document}